\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=27mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Mixing windows on Ramanujan graphs and bigraphs},pdfauthor={Mack Grenfell},pdfsubject={Non-backtracking walks, ordinary random walk and relative entropy},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\one}{\mathbf 1}
\newcommand{\e}{\mathrm e}
\newcommand{\pa}[1]{\left(#1\right)}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Mixing windows on Ramanujan\\graphs and bigraphs\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill Version 1.2\enspace$\cdot$\enspace 30 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
On every fixed-degree Ramanujan graph, a non-backtracking walk mixes in total variation in a bounded window about $L=\log_q n$, where the degree is $q+1$. In $L^2$ the latest possible centre is $L+\log_q L$, on both vertices and directed edges. Two vertices with identical neighbours force the delay. We construct such graphs in every degree. Averaging the squared error over starting vertices restores the bounded window about $L$. We prove the variance asymptotic of Nestoridi and Sarnak when $L-t\to\infty$ and bound the sum of squared relative errors through any fixed multiple of $L$. We also treat biregular graphs, and obtain mixing times to bounded error for ordinary walk in total variation and $L^p$ for $1<p<2$, with a limiting profile in relative entropy.\par
\endgroup

\section{The bounded window}
All graphs are finite, simple and connected. First take a $(q+1)$-regular graph on $n$ vertices, $q\ge2$. Assume that every adjacency eigenvalue apart from $\pm(q+1)$ lies in $[-2\sqrt q,2\sqrt q]$. The walk chooses a uniform neighbour, then a uniform neighbour other than the vertex just left. For a directed-edge start it begins with the specified edge, and a step moves to the next edge. Compare with the uniform law on the state space, restricted in a bipartite graph to the side allowed by time and start. For edges use the side of the tail. Let $D_t$ be the maximum total variation distance over starts.
\begin{theorem}\label{reg}
Put $N=n$ for vertices or $N=n(q+1)$ for directed edges, and choose $m=\lceil\log_q N\rceil$ or one more. For all integers $h\ge0$,
\[
 D_{m+2h}\le
 \begin{cases}
 (1+h)q^{-h} &\text{on vertices},\\
 (1+(1+\sqrt q)h)q^{-h} &\text{on directed edges}.
 \end{cases}
\]
For $t\ge1$ the respective lower bounds are $1-2(q+1)q^{t-1}/N$ and $1-2q^t/N$.
\end{theorem}
The lower bounds count possible paths. The two choices of $m$ cover both parities. For example, on any cubic Ramanujan graph the vertex bound at $m+22$ is $12/2048$, independent of graph size and starting point.

\topic{Vertex proof}
Let $P_t$ be the endpoint kernel and $A$ the adjacency matrix. Then
\[
 P_0=I,\qquad P_1=A/(q+1),\qquad qP_{t+2}=AP_{t+1}-P_t\quad(t\ge0).
\]
Indeed the length-two count is $A^2-(q+1)I$. For $t\ge1$ prepend one edge to the length-$(t+1)$ paths and remove $q$ forbidden initial reversals per path of length $t$. Divide by the path count. Put $r=\sqrt q$. On a nontrivial eigenvector of eigenvalue $2rx$, the multiplier $z_t$ of $r^tP_t$ satisfies
\[
 z_0=1,\qquad z_1=2qx/(q+1),\qquad z_{t+2}=2xz_{t+1}-z_t.
\]
The recurrence preserves
\[
 (z_t-xz_{t+1})^2+(1-x^2)z_{t+1}^2
 =z_t^2+z_{t+1}^2-2xz_tz_{t+1}=1-\frac{4qx^2}{(q+1)^2}.
\]
In particular $|z_{t+2}-z_t|\le2$ throughout $[-1,1]$, including the endpoints.

For a starting vertex $v$ and event $S$, denote the probability error by $e_t$. The constant eigenvector and, if present, the alternating eigenvector give exactly the reference law. The two parts of a regular bipartite graph have the same size. In an orthonormal eigenbasis for counting measure, the remaining terms give
\[
 r^t e_t=\sum_i a_i b_i z_{i,t},\qquad a_i=\phi_i(v),\qquad
 b_i=\langle\phi_i,\one_S-|S|/n\rangle .
\]
Bessel's inequality gives $\sum a_i^2\le1$ and $\sum b_i^2\le |S|(1-|S|/n)\le n/4$. Consequently
\begin{equation}\label{increment}
 |r^{t+2}e_{t+2}-r^te_t|\le 2\sum_i|a_i b_i|\le\sqrt n .
\end{equation}
Start the sum at $m$. Since $|e_m|\le1$ and $\sqrt n\le r^m$, the rescaled error after $h$ increments is at most $r^m+h\sqrt n$. Divide by $r^{m+2h}$ and take the supremum over $S$.\hfill$\square$

\topic{Relation to previous work}
Lubetzky and Peres \cite[Proposition 3.1 and Theorem 3.5]{lp} give the directed-edge decomposition and a window of order at most $\log\log n$. Nestoridi and Sarnak \cite[Theorem 1.1]{ns} obtain a bounded vertex window with logarithmic girth. In fact their Lemma 4.3 and the identity following (18) give the multiplier estimate immediately. In terms of the first-kind Chebyshev polynomials it reads
\[
 z_{t+2}-z_t=\frac{2(qT_{t+2}(x)-T_t(x))}{q+1}.
\]
The point of \eqref{increment} is that the probability bound at the transition charges only the excess time. The variance asymptotic of \cite[Conjecture 1.8]{ns} is a separate question.

\topic{Edge proof}
For the transition operator $B$ on functions of edges and an adjacency eigenfunction $u$ of eigenvalue $\lambda$, its tail and head lifts $T,H$ satisfy
\[
 BT=H,\qquad BH=(\lambda H-T)/q .
\]
Distinct members of an orthonormal eigenbasis give mutually orthogonal spans since mixed inner products are adjacency matrix elements. Within a pair the correlation is $\lambda/(q+1)$, so only the trivial pairs collapse to lines. The orthogonal complement of all lifts has zero sums at both endpoints, and $B$ acts there as $-1/q$ times reversal.

On a two-dimensional block $M=rB$ has determinant one and trace $\lambda/r\in[-2,2]$. Its unitary triangularization has diagonal $w,\bar w$ on the unit circle and off-diagonal entry of modulus at most $r$, by double stochasticity. For $f(z)=z^{t+2}-z^t$ the divided difference is
\[
 \frac{f(w)-f(\bar w)}{w-\bar w}=w^{t+1}+\bar w^{t+1},
\]
with the derivative at $w=\pm1$. Thus the diagonal of $f(M)$ has norm at most two and its off-diagonal part has norm at most $2r$. This gives $\norm{f(M)}\le 2+2r$, valid also on the reversal space. After removing the trivial lines, the point and centered indicator in \eqref{increment} have norms at most $1$ and $\sqrt N/2$. Repeating the same sum proves Theorem~\ref{reg}.\hfill$\square$

\topic{A real symmetric calculation for edges}
Here is the alternative edge argument used in the formal proof. Write $d=q+1$. For a function $f$ on directed edges let $O_f$ and $I_f$ be its outgoing and incoming sums at each vertex. Put
\[
 \mathcal K f(u,v)=O_f(v)+I_f(u)-d f(v,u),\qquad
 qBf(u,v)=O_f(v)-f(v,u).
\]
The first two terms in $\mathcal K$ are transposes of each other and reversal is symmetric. Direct summation gives
\[
 O_{\mathcal K f}=AO_f,\qquad I_{\mathcal K f}=AI_f,\qquad qB^2=B\mathcal K-I .
\]
Take a unit eigenvector $f$ of $\mathcal K$ with eigenvalue $\lambda$. If both sums vanish, applying reversal twice gives $\lambda^2=d^2$. Thus for $\lambda\ne\pm d$ the adjacency bound applies, and the reference expectation of $f$ vanishes since it is the vertex reference applied to $O_f/d$. Put $x=\lambda/(2r)$. The last identity gives the same recurrence as for the vertex multipliers, now with initial terms $f,rBf$. Induction gives
\[
 (rB)^{t+2}f-(rB)^t f=-2T_t(x)f+2rT_{t+1}(x)Bf .
\]

When $\lambda=sd$, $s=\pm1$, each of $I_f,O_f$ changes by a factor $s$ across every edge. This follows by summing squared edge differences with that sign. Set $\delta=I_f-sO_f$. Then
\[
 \sum_v\delta(v)^2=\sum_{(u,v)} f(u,v)\big(\delta(v)-s\delta(u)\big)=0.
\]
With $P(u,v)=O_f(u)/d$ we have $BP=sP$, and substituting $I_f=sO_f$ in the eigenvalue equation yields $B(f-P)=(s/q)(f-P)$. The reference expectation is $s^tP$. After its subtraction the rescaled difference is $-(s/r)^t(f-sBf)$.

In both cases the difference is $a f+bBf$ with $|a|\le2$, $|b|\le2r$. Expand a test function in the orthonormal eigenbasis of $\mathcal K$. Parseval bounds the two sums before applying $B$ by $2$ and $2r$ times the test norm. Contraction gives the claimed bound. In particular, the extra modes at $\pm d$ cause no loss.

\topic{A collision criterion for vertices}
Fix a start $v$, write $p_t=P_t(v,\cdot)$, and let $a=2$ in the bipartite case and $a=1$ otherwise. For two independent walks from $v$, the probability of a common endpoint at time $t$ is $c_t=\sum_w p_t(w)^2$. Equivalently it is the fraction of ordered pairs of admissible paths that end together, counting a path paired with itself. Put
\[
 E_t=\Big(n\sum_w (p_t(w)-\pi_{v,t}(w))^2\Big)^{1/2}.
\]
Here $\pi_{v,t}$ denotes the reference law. Since $p_t$ is supported on the allowed side, $E_t^2=nc_t-a$. The $L^2$ distance of the density from one on that side is $E_t/\sqrt a$.

For either vertex time $m$ in Theorem~\ref{reg} and every $h\ge0$,
\begin{equation}\label{shift}
 \big|q^h E_{m+2h}-E_m\big|\le 2h.
\end{equation}
Indeed, replace the indicator in \eqref{increment} by any test of counting norm one. Bessel gives $\sum b_i^2\le1$, so the rescaled difference against the test is at most two. By duality and the reverse triangle inequality, $|r^{t+2}E_{t+2}-r^tE_t|\le2\sqrt n$. Sum and use $r^m\ge\sqrt n$.

Consequently for each $C\ge0$, the inequalities $nc_m\le C^2+a$ at both times are equivalent to
\[
 E_{m+2h}\le(C+2h)q^{-h}
 \quad\text{for both times and every }h\ge0 .
\]
For the converse take $h=0$. More generally, $E_{m+2h}\le B$ implies $nc_m\le(q^hB+2h)^2+a$. Thus a bounded $L^2$ window in a fixed-degree family is equivalent to $nc_m=O(1)$ uniformly over starts and both times. Here a bounded window requires small distance at \emph{all} sufficiently late fixed offsets and beyond. On the early side Cauchy--Schwarz on the support gives $E_t^2\ge n/((q+1)q^{t-1})-a$ for $t\ge1$. The next two sections separate the worst start from the average in \cite[Conjecture 1.8]{ns}.

\section{How late can a single start mix?}\label{worst}

Write $d=q+1$, $r=\sqrt q$, $L=\log_q n$, and restore the starting vertex in $E_t(v)$ and $c_t(v)$. Two distinct vertices with identical neighbourhoods will be called twins.

\begin{theorem}\label{delay}
Under the hypotheses of Theorem~\ref{reg}, for every vertex $v$ and fixed $C>0$,
\begin{equation}\label{worstup}
 E_t(v)^2\ll_{q,C} n(1+t)q^{-t}\qquad(0\le t\le CL).
\end{equation}
For each $q\ge2$ there are arbitrarily large such graphs with twins. At either twin $u$, for every $t\ge0$,
\begin{equation}\label{twineq}
 q^t c_t(u)\ge \frac{q-1}{q+1}\lfloor t/2\rfloor .
\end{equation}
The examples can be taken bipartite for every $q$, and non-bipartite for every odd prime power $q$.
\end{theorem}

Consequently the largest possible order of $nc_m(v)$ at \emph{both} times of the collision criterion is $\log n$. For any fixed degree the latest possible $L^2$ transition has a bounded window about
\[
 L+\log_q L .
\]
Precisely, the supremum of $E_t(v)$ over graphs, starts and times $t\ge L+\log_q L+h$ tends to zero as $h\to\infty$. For $t\le 2L$ this follows from \eqref{worstup}, and for $t>2L$ use $E_t(v)^2\le n(1+t)^2 q^{-t}$ from the two-step multiplier bound. In the examples $E_t(u)$ tends uniformly to infinity for $0\le t\le L+\log_q L-h$ as $h\to\infty$. For $t\ge L/2$ use \eqref{twineq}, and earlier use the support bound. These conclusions also hold after division by $\sqrt a$ to use the accessible side.

\subsection{A local estimate at the spectral edge}
For every integer $0\le j\le L$ a ball $B_j$ of radius $j$ about $v$ has
\begin{equation}\label{balls}
 q^j/12\le |B_j|\ll_q q^j .
\end{equation}
Indeed $T_j(A/(2r))\delta_v$ is supported there. Its sum is $(r^j+r^{-j})/2$ and its squared counting norm is at most $1+2q^j/n$, by the spectral hypothesis. Use Cauchy--Schwarz for the lower bound and count paths for the upper bound.

Take an integer $1\le R\le L/2$ and let $H$ be the adjacency matrix on the induced ball $B_R$. Put $b=1/R$ and $x=2r\cosh b$. Extending a test vector by zero, its Rayleigh quotient is at most $2r+d|B_R|/n$ by projection onto constants. Since $H$ has nonnegative entries this also bounds its norm. For $n$ sufficiently large, uniformly in $R$,
\[
 \norm H\le 2r+(x-2r)/2,\qquad x-\norm H\gg_q R^{-2}.
\]
Write $f=(xI-H)^{-1}\delta_v$. The Neumann series is nonnegative. We claim
\begin{equation}\label{green}
 f(v)\ll_q R .
\end{equation}

If $y$ is adjacent to $w$ in the ball and $\operatorname{dist}(v,w)\le R-k$, then
\[
 f(w)\ge b_k f(y),\qquad
 b_k=\frac{\sinh((k+1)b)}{r\sinh((k+2)b)} .
\]
Indeed $b_0=1/x$. For $k\ge1$ all $q$ other neighbours of $w$ are in the ball, and each has value at least $b_{k-1} f(w)$ by induction. Use $xf\ge Hf$ and $b_k=(x-qb_{k-1})^{-1}$. Multiplying along a shortest path of length $j\le R/2$ gives
\[
 f(w)\ge r^{-j}\frac{\sinh((R-j+1)b)}{\sinh((R+1)b)}f(v)
 \gg q^{-j/2} f(v).
\]
For $l=\lfloor R/2\rfloor$, summation by parts and \eqref{balls} give
\[
 \sum_{w\in B_l}q^{-\operatorname{dist}(v,w)}
 =q^{-l}|B_l|+(1-1/q)\sum_{j<l}q^{-j}|B_j|\gg R .
\]
Thus $R f(v)^2\ll\norm f_2^2\le f(v)/(x-\norm H)$, proving \eqref{green}. The diagonal at $v$ of $(xI+H)^{-1}$ is at most $f(v)$ by the same series.

\topic{From the ball to the walk}
For $|\lambda|\le\norm H$ we have
\[
 |z_R(\lambda/(2r))|^2\ll_q (x-\lambda)^{-1}+(x+\lambda)^{-1}.
\]
Inside the Ramanujan interval the invariant and two-step bound give the minimum of $(1+R)^2$ and $(1-\lambda^2/(4q))^{-1}$, taking the latter as infinity at an endpoint. Outside, write $|\lambda|=2r\cosh y$ with $0<y\le b$. The recurrence gives
\[
 z_R(\cosh y)=\cosh(Ry)+\frac{q-1}{q+1}\coth y\,\sinh(Ry)=O(R),
\]
and $z_R$ has parity $R$. This proves the estimate since $x-2r\asymp_q R^{-2}$.

Every power through degree $R$ applied to $\delta_v$ agrees for $A$ and $H$ after extension by zero. The spectral theorem on the ball and \eqref{green} now give
\[
 q^R c_R(v)=\norm{z_R(H/(2r))\delta_v}_2^2\ll_q R .
\]
To go further use
$z_t=2T_{\lfloor t/2\rfloor}z_{\lceil t/2\rceil}-z_{t\bmod 2}$,
by the recurrence. On the nontrivial spectrum the first-kind polynomial is bounded by one. Halving a bounded number of times for $t\le CL$ therefore gives
$q^{t/2}E_t(v)/\sqrt n\ll_{q,C}\sqrt{1+t}$ by the triangle inequality. This proves \eqref{worstup}, enlarging constants for bounded $n$.

\subsection{Twins and the cost of returning}
Let $u,w$ be twins. From $u$ the second step lands at $w$ with probability $1/q$, and conditional on this event the preceding neighbour is uniform. Averaging over that neighbour leaves a uniform first step for the remaining walk. Thus
\[
 qP_{t+2}(u,\cdot)=P_t(w,\cdot)+R_t,
\]
where $R_t$ is nonnegative with mass $q-1$. Its support has size at most $d(q-1)q^t$ by counting paths whose second step escapes the pair. Squaring, dropping the cross term and applying Cauchy--Schwarz gives
\[
 q^{t+2}c_{t+2}(u)\ge q^t c_t(w)+(q-1)/d .
\]
Iterate with the twins interchanged to get \eqref{twineq}. In particular, at $t=\lceil L\rceil+j$ for any integer $j\ge0$,
\[
 E_t(u)^2\ge \frac{(q-1)\lfloor t/2\rfloor}{(q+1)q^{j+1}}-a .
\]
Neither inequality needs a spectral hypothesis.

\topic{Keeping twins in a Ramanujan lift}
Kahale \cite[Theorem 5.2]{kahale} constructs almost Ramanujan graphs with twins for prime $q$. Kamber and Kaufman \cite[Theorem 1.1]{kk} construct Ramanujan graphs with a growing set for which every neighbour is adjacent to exactly two members. We need a fixed pair and the exact spectral bound.

Start with $K_{d,d}$. Given a connected bipartite Ramanujan graph with twins $u,w$, fix the signs on all edges incident to either twin to be positive and choose independent uniform signs elsewhere. Write $J=G-\{u,w\}$ and $\mu_J(x)=\sum_M(-1)^{|M|}x^{|J|-2|M|}$, summed over matchings. The expected characteristic polynomial of the signed adjacency is
\begin{equation}\label{signed}
 x\left(x\mu_J(x)-2\sum_{i\sim u}\mu_{J-i}(x)\right).
\end{equation}
Replace the two twin basis vectors by their normalized sum and difference. The difference gives an isolated zero, the sum a star of weight $\sqrt2$. Every permutation cycle of length at least three uses a random edge just once and averages to zero. The remaining transpositions give matchings, with weight two on a matched star edge.

For $x>2r$ and any induced subgraph $F$ of $J$, the matching polynomial is positive, and the ratios $R(F,i)=\mu_{F-i}(x)/\mu_F(x)$ satisfy
\[
 R(F,i)=\left(x-\sum_{j\sim_F i}R(F-i,j)\right)^{-1},
 \qquad R(F,i)<1/r\quad\text{if }\deg_F i\le q .
\]
Indeed separate matchings according to the edge at $i$, if any, and induct from the empty graph. The neighbours have degree at most $q$ after deletion, and even for degree $d$ the denominator exceeds $2r-d/r>0$. In $J$ each neighbour of $u$ has degree $q-1$, so its ratio is less than $(2r-(q-1)/r)^{-1}=r/d$. Hence \eqref{signed} is positive for $x>2r$.

Order the fixed edges first. The interlacing family of Marcus, Spielman and Srivastava \cite[Definition 4.3 and Theorems 4.4, 5.2]{mss} gives, below this prefix, a completion whose largest signed eigenvalue is at most the largest root of \eqref{signed}. Bipartiteness gives the lower bound $-2r$. Form the two-sheeted lift by keeping sheets on positive edges and switching on negative edges. On sheet sums the adjacency is the original one and on differences it is the signed one. The lift is simple, regular and bipartite, and connected since $d>2r$ stays simple. The twins on either one sheet remain twins. Mark one pair and repeat.\hfill$\square$

\topic{Non-bipartite examples}
For every odd prime power $q$, there are also arbitrarily large non-bipartite Ramanujan graphs of degree $q+1$ with twins. We use the change of variables and generator squares of Kamber and Kaufman \cite[\S2]{kk}, then take a quotient by a subfield group.

Let $k$ run through positive powers of two, $k\ge2$, and put $Q=q^k$, $F=\mathbb F_Q$, $E=\mathbb F_{Q^2}$. Choose $s\in F$ with $s$ and $s-1$ both nonsquares. Indeed, for the quadratic character $\chi$ extended by zero, $\chi(-1)=1$ and
$\sum_x\chi(x(x-1))=-1$, by substituting $1-1/x$ for $x\ne0$. Summing $(1-\chi(x))(1-\chi(x-1))/4$ gives $(Q-1)/4$ choices. Every proper intermediate field over $\mathbb F_q$ lies in $\mathbb F_{q^{k/2}}$, whose elements are squares in $F$. Thus $s$ has degree $k$. Take $t\in E$ with $t^2=s$. Then $u=2t/(1+t)$ has degree $2k$ and is a square in $E$, since its norm to $F$ is $4s/(s-1)$.

Choose a nonsquare $\epsilon\in\mathbb F_q$ and set
\[
 D=\operatorname{diag}(\sqrt\epsilon,-\sqrt\epsilon),\qquad
 J=\begin{pmatrix}0&1\\s-1&0\end{pmatrix}
 \quad\text{over }F.
\]
For the $q+1$ solutions $(c_i,e_i)\in\mathbb F_q^2$ of $c_i^2-\epsilon e_i^2=-1$, put
\[
 X_i=(c_i I+e_i D)J,\qquad M_i=I+X_i/(1+t).
\]
Then $X_i^2=(1-s)I$, $\det M_i=u$, and the projective classes $\gamma_i$ of $M_i$ are closed under inversion by negating the pair. Apply Morgenstern's theorem \cite[Theorem 4.13(a), (16)]{mor} with the minimal polynomial of $u$ and $u$ as the residue of the variable. Its generators are represented, after negating $e_i$, by
\[
 \begin{pmatrix}1& c_i+e_i\sqrt\epsilon\\
 (u-1)(c_i-e_i\sqrt\epsilon)&1\end{pmatrix}.
\]
Conjugating by $\operatorname{diag}((1+t)^{-1},1)$ gives $M_i$, since $(u-1)(1+t)=t-1$. The polynomial has even degree and $u$ is a square, so the Cayley graph on $G=\operatorname{PSL}_2(E)$ with generators $\gamma_i$ is connected, non-bipartite and Ramanujan.

Take $H=\operatorname{PSL}_2(F)$ and join $Hg$ to $Hg\gamma_i$. No $\gamma_i$ is conjugate into $H$, since $(\operatorname{tr} M_i)^2/\det M_i=4/u\notin F$. Nor is $\gamma_i\gamma_j^{-1}$ for $i\ne j$. Indeed $M_iM_j^{-1}$ has determinant one and trace
\[
 (1-B)+(1+B)/t,\qquad B=c_i c_j-\epsilon e_i e_j .
\]
If $B=-1$, the difference of the pairs has norm zero, forcing $i=j$. Thus the trace lies outside $F$, whereas both determinant-one representatives of any conjugate of a member of $H$ have trace in $F$. This excludes loops and repeated neighbours everywhere. The quotient is connected and non-bipartite, and lifting functions to $G$ gives the Ramanujan bound. It has $Q(Q^2+1)$ vertices.

Finally $\operatorname{PGL}_2(F)$ lies in $G$ since every element of $F$ is a square in $E$. Each $\gamma_i^2$ is represented by $I+X_i$, of determinant $s$. Thus all $H\gamma_i^2$ equal the other coset of $H$ in $\operatorname{PGL}_2(F)$. This vertex shares all $q+1$ neighbours $H\gamma_i$ with $H$.\hfill$\square$

\topic{Example}
For $q=3$, take $k=2$, $\epsilon=2$, $i^2=2$ and $s=2+i$ in $\mathbb F_9$. The quotient has 738 vertices. At a twin, the numbers of ordered pairs of paths ending together at steps 7 and 8 are respectively 19,212 and 134,632, out of $2916^2$ and $8748^2$. The accompanying program enumerates the cosets using the invariant $g^{-1}\bar g$ on determinant-one matrices, with the bar denoting the nontrivial automorphism of $E/F$. Indeed equality of invariants means the two matrices differ on the left by an element of $\operatorname{SL}_2(F)$, and negating a matrix preserves its invariant.

\subsection{Locating the window for each start}
In fact a single collision probability specifies the centre to bounded error. Put $m=\lceil L\rceil$,
$F=\max(1,E_m(v))$. For each graph and start, use the centre
\[
 m+2\log_q F .
\]
The upper and lower window statements above hold uniformly with this choice. They hold also for worst-start distance if $F$ is formed with the worst start at $m$.

To see this, take $s=1$ for $x\ge0$ and $s=-1$ otherwise. The invariant in Section~1 equals
\[
 \tfrac12(1+|x|)(z_{t+1}-s z_t)^2
 +\tfrac12(1-|x|)(z_{t+1}+s z_t)^2 .
\]
Thus the change in $|z_t|$ is at most $\sqrt2$. Apply the reverse triangle inequality to the vectors of absolute spectral coefficients to obtain
\[
 |r^{t-m}E_t(v)-E_m(v)|\le\sqrt2\,|t-m| .
\]
The same estimate holds for the maximum over starts. If $j=t-m\ge 2\log_q F+h$, the upper bound is $q^{-h/2}+\sqrt2\,j r^{-j}$. On the early side consider any sequence with $2\log_q F-j\to\infty$. If $j\to-\infty$, support gives divergence. On any subsequence with $j$ bounded below, $F$ tends to infinity and $|j|=O(1+\log F)$, so $E_t(v)\sim r^{-j}F\to\infty$. These two cases exclude a bounded subsequence.

\topic{Directed edges}
The latest possible worst-start window on directed edges has the same centre $L+\log_q L$ to bounded error. Start at $e=(u,v)$ and let $H_t^e$ be the law of the head and $D_t^e$ the edge law, both with their reference laws subtracted. Write $\bar e=(v,u)$ and $\widetilde P_t(v,\cdot)$ for the centered vertex law. For $t\ge1$,
\[
 qH_t^e=d\widetilde P_t(v,\cdot)-H_{t-1}^{\bar e},\qquad
 qD_t^e(y,z)=H_{t-1}^e(y)-D_{t-1}^e(z,y).
\]
The first identity removes the forbidden first step from $v$ and the second removes the last reversal. The uniform laws on the prescribed sides obey the same identities. Apply \eqref{worstup} in counting norm, iterating first one identity and then the other. After multiplication by $r^t$, each iteration sums a geometric series of ratio $1/r$ (lifting from heads to edges costs $\sqrt d$). Both counting norms are $O_{q,C}(\sqrt{1+t}\,q^{-t/2})$ through time $CL$. Multiply the edge norm by $\sqrt{nd}$ for density error. Contraction handles later times by starting at $\lfloor 2L\rfloor$ for large $n$ and using the blocks of Section~1 for bounded $n$. Conversely the vertex law at time $t$ is the tail projection after $t$ edge steps from a uniformly chosen first edge. Projection and averaging contract the density norm, so the example in Theorem~\ref{delay} supplies the edge lower bound as well.

\section{Variance averaged over the starting vertex}\label{average}

For $t\ge1$ put $N_t=dq^{t-1}$, $d=q+1$, $L=\log_q n$ and
\[
 V_t=\frac{N_t}{n}\sum_v\big(c_t(v)-a/n\big)
     =\frac{N_t}{n^2}\sum_v E_t(v)^2 .
\]
Nestoridi and Sarnak \cite[Conjecture 1.8]{ns} ask for $V_t\sim1$ at every $t<2L$ for their Ramanujan graphs, whose spectral hypothesis excludes $-d$. Sarnak and Zubrilina \cite[\S3]{sz} obtain this asymptotic up to $(2-\epsilon)L$ for a family of arithmetic graphs.

\begin{theorem}\label{averaged}
Under the hypotheses of Theorem~\ref{reg}, for fixed $C>0$,
\[
 V_t=1+O_q\big((1+L-t)^{-1}\big)\quad(1\le t\le L),
 \qquad
 \sum_{1\le t\le CL}|V_t-1|^2\ll_{q,C}1 .
\]
\end{theorem}

In particular, on vertex-transitive graphs the bound on $V_t$ controls every start. In general the root mean square of $E_t(v)$ over $v$ has a bounded window about $L$, by the support bound and \eqref{shift}. We get $V_t\sim1$ whenever $L-t\to\infty$. In any interval of $H\to\infty$ times up to $CL$ the same asymptotic holds outside $o(H)$ times, since at most $O_{q,C}(\epsilon^{-2})$ times have error above $\epsilon$. The estimates leave open the pointwise asymptotic at and beyond $L$.

\subsection{Counting loops and controlling polynomials}
Write $\tau=n^{-1}\operatorname{tr}$, and $\tau_*$ for the same sum restricted to the nontrivial spectrum, still divided by $n$. Let $M_j$ count non-backtracking walks of length $j$, with weight $q^{-j/2}$ each, and $M_0=I$. With $U_j$ the second-kind Chebyshev polynomial evaluated at $A/(2r)$, the recurrence gives
\[
 M_j=U_j-q^{-1}U_{j-2}\quad(j\ge2),\qquad M_1=U_1,\qquad
 V_t=\frac qd\,\tau_*(M_t^2).
\]
Here $M_t=(d/q)r^tP_t$ for $t\ge1$.

Call a positive-length closed non-backtracking walk a core if its last edge does not reverse its first. Count walks with their start and direction. Let $b_k$ be the mean over vertices of the weight of length-$k$ cores based there, and put $B_s=\sum_{1\le k\le s}b_k$, zero for $s\le0$. Removing matching initial and reversed final edges gives a unique core with a tail. For a given core a tail of length $j\ge1$ has $(d-2)q^{j-1}$ choices, each costing $q^{-j}$ for the two traversals. In particular
\begin{equation}\label{avtails}
 \tau(M_k)\le B_k\quad(k\ge1),\qquad
 \sum_{k=1}^s\tau(M_k)\le\sum_{k=1}^s B_k .
\end{equation}
Set $D=\lfloor2L\rfloor$. Our main estimate, with integer indices throughout, will be
\begin{equation}\label{avZ}
 Z=\max_{1\le u\le D}u^2 B_{D-u}\ll_q1 .
\end{equation}

First keep $Z$ on the right of the estimates. For fixed $C>0$ and any real coefficients we claim
\begin{equation}\label{avgram}
 \tau_*\left(\left(\sum_{j=0}^{\lfloor CD\rfloor} \alpha_j W_j\right)^2\right)
 \ll_{q,C} (1+Z)\sum_j\alpha_j^2,\qquad W_j=M_j\ \text{or}\ U_j .
\end{equation}
Indeed $M_iM_j$ is a nonnegative combination of $M_{i+j-2k}$ for $0\le k\le\min(i,j)$, with coefficient one for $k=0$. After $k\ge1$ cancellations the surviving path determines the junction. If $l$ of its two pieces are nonempty, the deleted excursion has $(d-l)q^{k-1}$ choices, with its first edge avoiding the $l$ adjacent surviving edges, and weight $q^{-k}$. Thus the coefficients are at most $d/q$ and the coefficient of $I$ in $M_i^2$ is exactly $d/q$ for $i\ge1$. For $i,j\le D/4$, use $B_k\le4Z/D^2$ for $k\le D/2$ in \eqref{avtails} to obtain
\[
 0\le\tau(M_iM_j)\ll_q \one_{\{i=j\}}+Z/D .
\]
This proves \eqref{avgram} to degree $D/4$ even with $\tau$, by Cauchy--Schwarz. It passes to $U_j=\sum_{k=0}^{\lfloor j/2\rfloor}q^{-k}M_{j-2k}$ by the triangle inequality and the geometric series. To double the number of indices on the nontrivial spectrum use
\[
 U_{s+j}=2T_sU_j+U_{s-j-2}\quad(0\le j<s),\qquad U_{-1}=0,
\]
where $T_s$ has norm at most one there. Thus control on indices $0,\ldots,s-1$ controls $0,\ldots,2s-1$ with a constant loss. A bounded number of doublings and the formula for $M_j$ prove \eqref{avgram}.

\subsection{Inserting loops along shortest paths}
Assume $Z\ge1$ and take $u$ attaining the maximum in \eqref{avZ}. The core lengths in
\[
 I=(D-2u,D-u]\cap\mathbb N_{\ge1}
\]
have total mean weight $b=B_{D-u}-B_{D-2u}\ge3Z/(4u^2)$. For a directed edge $e$ let $F(e)$ count with weights the cores of these lengths at its head which can follow $e$ and precede its reversal. The mean over all directed edges is $(d-2)b/d$, since precisely two incoming edges are excluded. With the uniform edge norm,
\[
 \norm F_2\ll_q\sqrt{u(1+Z)} .
\]
Indeed $F(e)$ is bounded by the corresponding diagonal entry of $\sum_{k\in I} M_k$. Its nontrivial part has mean squared entry on the diagonal at most its normalized squared Hilbert--Schmidt norm, bounded by \eqref{avgram}. Every entry of the trivial part is $O_q(q^{D/2}/n)=O_q(1)$ by a geometric sum. For bounded $u$ the mean and norm estimates already bound $Z$.

Take $h=\lfloor u/10\rfloor$ and suppose $u$ sufficiently large in terms of $q$. The total weight of loops starting with $e$, with these core lengths and tail length $j\ge1$, is
\[
 q^{-1}(B^{j-1}F)(e)
\]
for the directed-edge transition $B$ of Section~1. There are $q^{j-1}$ choices after the specified first edge and the two tail traversals cost $q^{-j}$. Sum over an even number of consecutive $j$ in $[h,2h]$, omitting at most one. The constant part of the sum is $\gg_q hb$ and the alternating part cancels. The remaining part has norm $O_q(h^2 q^{-h/2}\norm F_2)$, since on the nontrivial space $\norm{B^k}\ll_q (1+k)q^{-k/2}$ by the triangular blocks of Section~1 (the divided difference of $z^k$ has modulus at most $k$ on the unit circle). As $b\ge3Z/(4u^2)$ and $Z\ge1$, the error divided by $hb$ is exponentially small in $h$. By Chebyshev's inequality all but an exponentially small fraction of vertices are good, meaning that \emph{each} outgoing edge supplies loop weight $\gg_q hb$.

Let $J=(D-2u,D-u+5h]\cap\mathbb N_{\ge1}$ and $K=\sum_{k\in J}M_k$. For a pair $v,w$ at distance $\ell\in[h/3,h]$ fix a shortest path. If all its interior vertices are good, insert one loop at any one of them, choosing the first edge off the path, distinct from the two path edges there. Each resulting walk is non-backtracking and has length in $J$. Its first departure from the chosen path identifies the insertion position, and removing the known prefix and suffix recovers the loop. Thus
\[
 K(v,w)\gg_q q^{-\ell/2} h^2 b .
\]
The trivial contribution is $O_q(q^{(D-u+5h)/2}/n)=O_q(q^{-(u-5h)/2})$, negligible here since $h^2b\gg_q1$.

The ball bounds \eqref{balls} give $\gg_q nq^j$ ordered pairs of distances in $(j-c,j]$ for a sufficiently large fixed integer $c=c(q)$. For $h/2\le j\le h$, only an exponentially small fraction of these pairs can have a chosen path meeting a bad vertex. Indeed among all non-backtracking paths of any given length each specified position is uniform, and there are $O_q(nq^j)$ paths of lengths at most $j$. Sum over the positions. Using $\gg_q h$ disjoint such intervals and summing the squared entries after deleting the trivial part gives
\[
 u Z^2\ll_q h^5 b^2\ll_q \tau_*(K^2)\ll_q u(1+Z)
\]
by \eqref{avgram}. This proves \eqref{avZ}.

\subsection{The variance and its exceptional times}
For $1\le t\le L$ with $D-2t\ge1$, cancellation and \eqref{avtails} give
\[
 0\le \tau(M_t^2)-d/q\ll_q \sum_{k=1}^{2t} B_k\ll_q (D-2t)^{-1}.
\]
Deleting the trivial terms costs $O_q(q^t/n)$. Together with the uniform bound from \eqref{avgram} this proves the first estimate of Theorem~\ref{averaged}.

Let $\mu$ have mass $1/n$ per nontrivial eigenangle $\theta\in[0,\pi]$ counted with multiplicity, so the eigenvalue is $2r\cos\theta$. Put $Y=[1/D,\pi-1/D]$. The mass outside $Y$ is $O_q(D^{-3})$. Indeed the sum of $U_j(\cos\theta)$ over $0\le j<D$ is $\gg D^2$ for $0\le\theta\le1/D$ by $U_j(\cos\theta)=\sin((j+1)\theta)/\sin\theta$, with endpoint values by continuity. At the other end alternate the signs. Now use \eqref{avgram}. Thus deleting these angles from $V_t$ costs $O_{q,C}(D^{-1})$ for $t\le CL$.

On $Y$ put $d\nu=d\mu/\sin^2\theta$. For $S(\theta)=\sum_{j=1}^D\sin^2(j\theta)$ one has $S\gg D$ there. This follows by summing cosines when $\sin\theta\ge2/D$, and otherwise by taking $j$ between $D/8$ and $D/4$ for large $D$. Since $\int_Y S\,d\nu\ll_q D$ by \eqref{avgram}, $\nu$ has bounded mass. Duality in the same estimate yields, for fixed $C'>0$,
\begin{equation}\label{avbessel}
 \sum_{1\le j\le C'D}\left|\int_Y f(\theta)\sin(j\theta)\,d\nu\right|^2
 \ll_{q,C'} \norm f_{L^2(\nu)}^2 .
\end{equation}
Indeed the squared norm of $\sum_j\alpha_j\sin(j\theta)$ in $L^2(\nu)$ is the squared norm of $\sum_j\alpha_j U_{j-1}$ in $L^2(\mu|_Y)$. The bound \eqref{avbessel} holds also for cosines. Insert $1=\sum_{i=1}^D \sin(i\theta)w_i(\theta)$ with $w_i=\sin(i\theta)/S$. Multiply the sine by the cosine and use the two shifted sines in \eqref{avbessel}, enlarging $C'$ by one and reflecting negative indices. The triangle inequality in $\ell^2$ gives the result since $\sum_i w_i^2=1/S\ll1/D$ implies $\sum_i\norm{fw_i}_{L^2(\nu)}\ll\norm f_{L^2(\nu)}$.

Finally
\[
 \sin\theta\, M_t(\theta)
 =(1-q^{-1})\cos\theta\sin(t\theta)+(1+q^{-1})\sin\theta\cos(t\theta),
\]
where $M_t(\theta)$ denotes the multiplier. Its square is a constant in $t$ plus bounded functions of $\theta$ times $\sin(2t\theta)$ and $\cos(2t\theta)$. Integrating against $(q/d)\nu$ and using \eqref{avbessel} gives $\sum_{1\le t\le CL}|V_t-\gamma_n|^2\ll_{q,C}1$ for a common constant $\gamma_n$, including the cost of the deleted angles. On the first $\lfloor\min(C,1/2)L\rfloor$ times the first estimate gives $V_t=1+O_q(1/L)$, so $|\gamma_n-1|\ll_{q,C}L^{-1/2}$. This proves the theorem.\hfill$\square$

\section{Two degrees and the zero eigenspace}
Let $G$ be bipartite with degrees $K+1$ on $U$ and $k+1$ on $V$, for fixed $K>k\ge2$. Let $A$ be the biadjacency matrix, with rows in $U$. Put $Q=Kk$, $r=\sqrt Q$ and $N=|E|$. We impose the following condition on each nonzero singular value $s$ other than the top value $\sqrt{(K+1)(k+1)}$:
\begin{equation}\label{adj}
 \sqrt K-\sqrt k\le s\le\sqrt K+\sqrt k .
\end{equation}
This is the adj-Ramanujan condition of Evra, Feigon, Maurischat and Parzanchevski \cite[(1.3)--(1.4)]{efmp}. It allows zeros on both sides. The lower bound on \emph{positive} singular values is essential to the argument.

\begin{theorem}\label{bi}
Start at any directed edge. Compare with uniform measure on the $N$ edges of the current orientation. With $m=\lceil\log_Q N\rceil$ one has
\[
 D_{2t}\ge1-Q^t/N,\qquad D_{2(m+h)}\ll_{K,k} k^{-h}\quad(h\ge0).
\]
The non-backtracking window is bounded about $\log_r N$ individual steps, also for the endpoint law from any vertex with uniform first step.
\end{theorem}

Compare \cite[Theorems 4.13, 4.16 and 4.17]{efmp}, which include a logarithmic-logarithmic window under the stronger Ramanujan condition and a bounded window with logarithmic girth. Here we require neither transitivity nor a bound on the size of the kernel. We prove a norm estimate at the same time, for later use.

\begin{lemma}\label{positivity}
Let $F_j$ be centered densities relative to uniform probability on a finite set of size $N$. Here centered means a probability density minus a reference density bounded by two. Let $b>1$, $0\le c<1$, $H_j=F_j+cF_{j-1}$ and $F_{-1}=0$. Suppose for $j\ge3$ that
\begin{equation}\label{diff}
 \norm{H_j-b^{-1}H_{j-2}}_2\le C\sqrt N\, b^{-j/2}.
\end{equation}
Let $m=\lceil\log_b N\rceil$. For $1\le p<2$, $a=1-1/p$, one has
\[
 \norm{F_j}_p\ll (N/b^j)^a\quad(0\le j\le m+1).
\]
For $h\ge0$ one has
\[
 \norm{F_{m+h}}_p\ll
 \begin{cases}
 (1+h)b^{-h/2}& c=0,\\
 c^h& b^{-1/2}<c<1 .
 \end{cases}
\]
Constants may depend on $b,c,C,p$. For $j\le m+1$ and for the implied constants in the last display the dependence on $p$ can be bounded by $O((2-p)^{-1})$.
\end{lemma}
\begin{proof}
Write $Y_j=H_j-b^{-1}H_{j-2}$ for $j\ge3$. Its $L^1$ norm is bounded, so interpolation with weight $2a$ on \eqref{diff} gives $\norm{Y_j}_p\ll (N/b^j)^a$. The starting terms $H_0,H_1,H_2$ obey the same estimate by the bound $N^a$ for any probability density. Expanding $H_j$ backwards gives
\[
 \norm{H_j}_p\ll (N/b^j)^a\sum_{i\ge0} b^{-i(1-2a)}
 \ll (2-p)^{-1}(N/b^j)^a .
\]
For $j\le m+1$ use positivity. The density at $j$ is bounded pointwise by $H_j+2(1+c)$, and $(N/b^j)^a$ is bounded below in this range. This proves the early estimate even if $cb^a>1$.

After $m$ sum the $L^2$ bounds on $Y_j$ in $L^p$ to obtain
$\norm{H_{m+h}}_p\ll ((2-p)^{-1}+h)b^{-h/2}$, starting from $m$ or $m+1$ (if $m=0$, start instead from indices 1 and 2). This suffices for $c=0$. For $c>b^{-1/2}$ iterate $F_j=H_j-cF_{j-1}$ from $m$. The sum after division by $c^h$ converges by $1/(c\sqrt b)<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bi}]
Work on edges oriented $U\to V$. The two-step transition $P$ is doubly stochastic because each individual step preserves the corresponding uniform laws. For a unit singular pair $Ag=sf$, $A^*f=sg$, let $T(u,v)=f(u)$ and $H(u,v)=g(v)$. Direct averaging gives
\[
 PT=(sH-T)/k,\qquad PH=(sPT-H)/K .
\]
The spans for distinct pairs in an orthonormal singular decomposition are orthogonal. Within a pair, in counting measure, $\langle T,H\rangle=s$, $\norm{T}^2=K+1$, $\norm{H}^2=k+1$. Only the top pair collapses, giving the constants. On the two separate spaces of lifts from $\ker A^*$ and $\ker A$ the eigenvalues are $-1/k$ and $-1/K$, respectively. On the orthogonal complement of all lifts both endpoint sums vanish, so each step is negative reversal divided by the number of choices and $P=I/Q$ there.

On each remaining positive block $rP$ has determinant one and trace $(s^2-K-k)/r\in[-2,2]$. The unitary triangularization used in the edge proof gives
\[
 \norm{(rP)^j-(rP)^{j-2}}\le 2+2r\qquad(j\ge2)
\]
on these blocks and on the $-1/K,1/Q$ spaces. The factor $P+k^{-1}I$ cancels the whole $-1/k$ space, irrespective of dimension. Thus on the orthogonal complement of the constants,
\[
 \norm{(P^j-Q^{-1}P^{j-2})+k^{-1}(P^{j-1}-Q^{-1}P^{j-3})}
 \le(2+2r)(1+r/k)r^{-j}\quad(j\ge3).
\]
These are operator norms in the original edge inner product. Applying the adjoint to a point density minus one, of norm at most $\sqrt N$ proves \eqref{diff} for $b=Q$, $c=1/k$. Reversing orientation merely interchanges the two zero directions. Lemma~\ref{positivity} with $p=1$ proves the upper bound since $k<r$. Counting the $Q^t$ paths gives the lower bound. Odd times follow by contraction. From a vertex, choose a uniform first edge and read the tail of the edge after the specified number of transitions. This projects the uniform reference to the appropriate uniform vertex law. Counting endpoints gives the corresponding lower bound since each side has size comparable to $N$.
\end{proof}

\topic{Consequences for both walks without reversals}
For regular graphs use $b=q$, $c=0$, and full-space uniform measure. The operator estimates in Section~1 give \eqref{diff} on applying the adjoints to a point density. Passing to the allowed parity class multiplies the norm of a centered density by a bounded factor. In the two-degree case convexity and projection give the bounds on vertices too. Thus each fixed $1<p<2$ has a bounded non-backtracking window. Early divergence follows by H\"older on the support. For the relative entropy, use
\[
 0\le u\log u-u+1\ll |u-1|^p\quad(u\ge0,\ 3/2\le p\le2),
\]
uniformly by Taylor expansion at one and the growth at infinity. Taking $p=2-1/(h+2)$ bounds the late entropy by $O((1+h)^2 b^{-h})$ in the regular case and $O((1+h)^2 k^{-2h})$ in the two-degree case, with $h$ in the respective time units. The logarithm of the reciprocal reference mass of the support is a lower bound before the window. For $p=2$ the regular case has the different worst-start behaviour of Section~\ref{worst}.

\section{Ordinary random walk}
Now allow immediate reversals. Count time in blocks of one step in a regular graph and two steps in a graph with unequal degrees. Measure tree distance in the same units at the ends of blocks. Write $n$ for the total number of vertices. Put
\[
 \begin{array}{c|cc}
 & b & u\\ \hline
 \text{regular} & q&0\\
 \text{two degrees} & Kk&K+k
 \end{array}
 \qquad
 \Prob(X=i)=\frac{1}{b+u+1}
 \begin{cases}b & i=1,\\u&i=0,\\1&i=-1.\end{cases}
\]
Let $v=\E X>0$, $\sigma^2=\operatorname{Var} X$, $L=\log_b n$ and let $\Phi$ be the standard normal distribution function. Logarithms without subscript are natural. For a starting vertex $x$ let $f_t$ be the density of the ordinary walk relative to the uniform law $\pi_t$ on the allowed vertices. Write
\[
 d_x(t)=\tfrac12\norm{f_t-1}_1,\qquad
 d_{p,x}(t)=\norm{f_t-1}_p,\qquad
 I_x(t)=\int f_t\log f_t\,d\pi_t .
\]
Use $t_{\TV}(\epsilon)$ and $t_p(\epsilon)$ for the first block times at which the corresponding worst-start distances are at most $\epsilon$. These distances and the relative entropy are nonincreasing by Markov contraction since the reference law evolves with the walk.

\begin{theorem}\label{ordinary}
In the settings of Theorems~\ref{reg} and \ref{bi}, uniformly in starting vertices as $n\to\infty$, the following hold.
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item For $|vt-L|\le A\sqrt t$ with fixed $A$,
\begin{equation}\label{tvformula}
 d_x(t)=\Phi\pa{\frac{L-\frac12\log_b t-vt}{\sigma\sqrt t}}+O_A(t^{-1/2}).
\end{equation}
For fixed $0<\epsilon<1$ this gives
\[
 t_{\TV}(\epsilon)=\frac{L}{v}-\frac{\sigma\Phi^{-1}(\epsilon)}{v^{3/2}}\sqrt L
 -\frac{\log_b L}{2v}+O_\epsilon(1).
\]
\item For fixed $1<p<2$, set $a=1-1/p$ and
\[
 \lambda_p=-\log \E b^{-aX}=-\log\frac{b^{1/p}+u+b^{1-1/p}}{b+u+1}>0.
\]
For every fixed $\epsilon>0$,
\begin{equation}\label{pformula}
 t_p(\epsilon)=\frac{a}{\lambda_p}\pa{\log n-\tfrac12\log\log n}+O_{p,\epsilon}(1).
\end{equation}
\item If $z=(vt-L)/(\sigma\sqrt t)>0$ and
$z^2=\log t-2\log\log t+s+o(1)$ for fixed $s\in\R$, then
\begin{equation}\label{klformula}
 I_x(t)\longrightarrow \frac{\sigma\log b}{\sqrt{2\pi}}\e^{-s/2}.
\end{equation}
\end{enumerate}
The lower bounds at the displayed scales hold for all connected graphs of the indicated degree types, without any spectral hypothesis.
\end{theorem}

For (i) the lower bound means the right side of \eqref{tvformula} minus a constant times $t^{-1/2}$. For (ii) it means a lower bound on the mixing time with bounded additive loss. In (iii) it means a lower bound on the limit inferior. All constants may depend on the degrees. Changing $s$ by a fixed nonzero amount in (iii) changes time by order $\sqrt{L/\log L}$, by differentiating $z^2-\log t+2\log\log t$ near the displayed times. Thus the entropy transition occurs later and in a narrower window than the total variation transition.

For non-bipartite regular Ramanujan graphs the leading Gaussian profile and the $L^p$ mixing times up to $O(\log\log n)$ are due to Lubetzky and Peres \cite[Theorem 1 and Proposition 6]{lp}. See also Ozawa \cite{ozawa} for an entropy argument for total variation cutoff. The two-degree setting is related to \cite[Corollary 4.14]{efmp}. We use the tree projection of \cite[\S2.1]{lp}. Keeping the mass of an individual radius, which is of order $t^{-1/2}$ near the center, is important in both (i) and (ii).

\subsection{The tree radius}
Lift the ordinary walk to the universal covering tree, starting at its root above $x$. Write $R_t$ for the distance to the root in block units, $w_j=\Prob(R_t=j)$, and $g_j$ for the density of the projected uniform sphere of radius $j$ in the same units. By symmetry on the tree,
\begin{equation}\label{mix}
 f_t=\sum_j w_j g_j .
\end{equation}
Only radii of the correct parity enter in the regular bipartite case. The sphere law is exactly the non-backtracking endpoint law. For radii in the sum, put $m=\lfloor L\rfloor$. For each $1<s<2$ the previous section gives
\begin{align}
 \norm{g_j}_s&\ll_s (n/b^j)^{1-1/s}\quad (0\le j\le m),\label{early}\\
 \norm{g_{m+h}-1}_s&\ll_s (1+h)\eta^h\quad(h\ge0)\label{late}
\end{align}
for some $\eta<1$ depending only on the degrees. Indeed, edge and vertex counts differ by fixed factors, which change the transition index by $O(1)$. In such a bounded overlap one can use either estimate with an enlarged constant. Also the support of $g_j$ has reference mass at most $C b^j/n$, without spectral assumptions.

Let $S_t$ be a sum of $t$ independent copies of $X$. Use the natural coupling in individual steps. At positive radius the outward probabilities in the regular case are $q/(q+1)$, and in the unequal case are $K/(K+1)$ and $k/(k+1)$ alternately in the order determined by the starting side. Summing the two signed steps and dividing by two gives exactly the displayed law of $X$. Use these independent free steps even at the root, changing a proposed inward step there to an outward one for the reflected process. The choice of probabilities depends only on the step number. In particular $R_t\ge S_t$.

\begin{lemma}\label{couple}
For $0\le a<1/2$ define a new probability $\Prob_a$ through time $t$ by the density $b^{-aS_t}/(\E b^{-aX})^t$. Then
\[
 \sup_j\Prob_a(R_t=j)\ll_a t^{-1/2},\qquad
 \sup_{t\ge1}\E_a (R_t-S_t)^2<\infty .
\]
At $a=0$ one also has
\[
 \sup_y\left|\Prob(R_t\le y)-\Phi\pa{\frac{y-vt}{\sigma\sqrt t}}\right|\ll t^{-1/2}.
\]
\end{lemma}
\begin{proof}
The free blocks remain independent with positive mean, since $b^{1-a}>b^a$. A root visit can occur only at a block boundary in the two-degree case. At time $i$ such a visit implies $S_i\le0$, of probability $O(\e^{-\gamma i})$ for some $\gamma>0$ by an exponential moment. Each visit changes the difference by at most two, so the time of the last visit has an exponential tail and the second moment is bounded.

Let $\ell=\lfloor t/2\rfloor$ and $Z=R_\ell-S_\ell$. Except with exponentially small probability $R_t=S_t+Z$. Conditional on the first $\ell$ blocks, the remaining free sum has largest atom $O_a(t^{-1/2})$ by Berry--Esseen for bounded independent identically distributed variables. This proves the atom estimate. Shifting the last sum by the integer $Z$ changes its distribution function by at most $O_a(Z/\sqrt t)$. Average and apply Berry--Esseen to $S_t$ at $a=0$.
\end{proof}

\subsection{Total variation}
Let $J=\lfloor L-\tfrac12\log_b t\rfloor$ and $\alpha=\sum_{j\le J}w_j$. The union of the first $J+1$ projected spheres has reference mass $O(b^J/n)=O(t^{-1/2})$, giving $d_x(t)\ge\alpha-O(t^{-1/2})$ on any such graph.

For the upper estimate, replace $g_j$ by $1$ for $j>m$. This costs $O(t^{-1/2})$ in $L^1$ by \eqref{late} and Lemma~\ref{couple}. Set $G=\sum_{J<j\le m}w_jg_j$. Using \eqref{early} with a fixed $1<p<2$ and summing a geometric series gives
\[
 \norm G_p\ll_p t^{-1/2}(n/b^J)^{1-1/p}\ll_p t^{-1/(2p)}.
\]
Total variation is the integral of the positive part of the excess density. The first radii contribute at most $\alpha$, and the replaced constant part has mass at most $1-\alpha$. Hence
\[
 d_x(t)\le \alpha+\int (G-\alpha)_+\,d\pi_t+O(t^{-1/2})
 \le \alpha+\alpha^{1-p}\norm G_p^p+O(t^{-1/2}).
\]
In the stated window $\alpha$ stays bounded away from zero by Lemma~\ref{couple}. The same lemma now gives \eqref{tvformula}. Substituting the displayed mixing time without its bounded remainder gives argument $\Phi^{-1}(\epsilon)+O_\epsilon(L^{-1/2})$. A sufficiently large constant shift in either direction dominates both errors, since the derivative of the argument is asymptotic to $-v/(\sigma\sqrt t)$ and the normal density is positive there.

\subsection{Summing over scales for the norm estimate}
A triangle inequality over the central radii of the tilted distribution would cost a power of $t$. The following estimate uses their different support scales.
\begin{lemma}\label{shell}
For $1<p<2$ and $a=1-1/p$ one has
\[
 \left\|\sum_{j\le m}w_j(g_j-1)\right\|_p
 \ll_p \left(\sum_{j\le m} w_j^p (n/b^j)^{p-1}\right)^{1/p}.
\]
\end{lemma}
\begin{proof}
Fix $p<s<2$ and $c=1-1/s$. Test against $h$ of norm one in $L^{p'}$, $1/p'=a$. Realize the finite probability space on $(0,1)$ by intervals, ordering the atoms by decreasing $|h|$ and splitting intervals as needed. Extend all functions by zero past 1. On $I_l=(b^{l-1}/n,b^l/n]$, $l\in\mathbb Z$, put
\[
 B_l=(b^l/n)^a\,\mathop{\rm ess\,sup}_{I_l}|h|.
\]
Then $\sum_l B_l^{p'}\ll 1$, by integrating $|h|^{p'}$ over the preceding interval. The $L^1$ bound two and \eqref{early} with H\"older on $I_l$ yield
\[
 \begin{aligned}
 \int_{I_l}|h(g_j-1)|
 &\ll B_l(n/b^l)^a\min(1,(b^{l-j})^c)\\
 &= B_l(n/b^j)^a\min(b^{a(j-l)},b^{(c-a)(l-j)}).
 \end{aligned}
\]
The minimum is summable in $j-l$. Multiply by $w_j$, apply sequence H\"older for each fixed difference and sum the differences. Duality proves the lemma.
\end{proof}

Write $U_j=\e^{\lambda_p t}b^{-aj}w_j$. By the change of measure of Lemma~\ref{couple},
\[
 U_j=\E_a\!\left[\one_{\{R_t=j\}} b^{-a(R_t-S_t)}\right].
\]
Therefore $\max_j U_j\ll_p t^{-1/2}$ and $\sum U_j\le1$. The sum is also bounded below by a positive constant by Jensen's inequality and the bounded second moment. Under $\Prob_a$, $R_t$ lies within $C_p\sqrt t$ of $\E_a S_t$ except on a set of probability $O_p(C_p^{-2})$, by the second moment and independence of free increments. Taking $C_p$ large and applying H\"older to this interval gives
\[
 \sum U_j^p\asymp_p t^{-(p-1)/2}.
\]
Put $A_t=n^a\e^{-\lambda_p t}t^{-a/2}$. Lemma~\ref{shell} bounds the early part of $f_t-1$ by $O_p(A_t)$. The late part has norm $O_p(t^{-1/2})$ by \eqref{late} and the untilted atom bound. Conversely, on every graph, positivity and the sphere support bound give
\[
 \norm{f_t}_p^p\ge\sum_j w_j^p\norm{g_j}_p^p
 \gg_p\sum_j w_j^p(n/b^j)^{p-1}\gg_p A_t^p.
\]
Thus $c_p A_t-1\le d_{p,x}(t)\le C_p(A_t+t^{-1/2})$ for suitable positive constants in the Ramanujan case. At the center in \eqref{pformula}, $A_t$ is bounded above and below by positive constants. Moving a fixed number of blocks changes it by an asymptotically geometric factor. This proves (ii).

\subsection{The relative entropy profile}
At the times in (iii) let $\alpha=\Prob(R_t\le m)$. Since $R_t\ge S_t$ and $z^2\sim\log t$, the exponential moment bound for the bounded free increments gives $\alpha=O(t^{-\delta})$ for some $\delta>0$. We claim
\begin{equation}\label{short}
 I_x(t)=(\log b)\E(L-S_t)_++o(1).
\end{equation}
For $j\le m$, the relative entropy of $g_j$ lies between $(L-j)\log b-O(1)$ by support and $(L-j)\log b+O(1)$ by \eqref{early}. For the latter use Jensen in the form $\int g\log g\le (s-1)^{-1}\log\int g^s$. For $j>m$ the same bound with \eqref{late} gives a summable sequence of upper bounds indexed by $j-m$. Convexity and the atom bound now give
\[
 I_x(t)\le(\log b)\E(L-R_t)_++O(\alpha+t^{-1/2}).
\]
For the reverse inequality give each $j\le m$ a separate label and all $j>m$ one further label. The entropy of this label is at most
\[
 -\alpha\log\alpha-(1-\alpha)\log(1-\alpha)+\alpha\log(m+1)=o(1).
\]
The relative entropy of a mixture is at least the average of the conditional relative entropies minus the entropy of the label. Indeed on each piece the mixture density dominates the conditional density times its weight. Apply the support lower bound to each early label and nonnegativity to the last. This argument needs no spectral assumption. Finally,
\[
 0\le\E(L-S_t)_+-\E(L-R_t)_+
 \le \big(\E(R_t-S_t)^2\,\Prob(S_t\le L)\big)^{1/2}=o(1).
\]
This proves \eqref{short}, with the lower inequality valid universally.

For completeness let $\varphi$ be the standard normal density. We show
\begin{equation}\label{gauss}
 \E(L-S_t)_+\sim \sigma\sqrt t\,\varphi(z)/z^2.
\end{equation}
The maximal lattice span $d$ of $X$ is two if $u=0$ and one otherwise. For lattice values $j$ of $S_t$ with $y=(vt-j)/(\sigma\sqrt t)$ in $[z,\log t]$ one has uniformly
\[
 \Prob(S_t=j)=(1+o(1))\frac{d}{\sigma\sqrt t}\varphi(y).
\]
Here are details to ensure relative accuracy in the tail. Put $\psi(\xi)=\log\E\e^{\xi X}$, and choose $\psi'(\xi)=j/t$, so $\xi=O(\log t/\sqrt t)$. Under the tilt $\e^{\xi S_t-t\psi(\xi)}$ the probability at its mean is $(1+o(1))d/\sqrt{2\pi t\psi''(\xi)}$. Indeed integrate the $t$-th power of the centered characteristic function on $[-\pi/d,\pi/d]$ with factor $d/(2\pi)$. Its modulus off any fixed neighborhood of zero is uniformly less than one by maximal span and continuity. Near zero its logarithm is $-\psi''(\xi)w^2/2+O(|w|^3)$ in frequency $w$, uniformly. Scaling by $\sqrt t$ and using a Gaussian majorant proves the estimate. Undo the tilt using
\[
 t\psi(\xi)-\xi j=-y^2/2+O(y^3/\sqrt t).
\]
Beyond $\log t$ the shortfall contribution is $O(t\e^{-c(\log t)^2})$ by an exponential moment. In the remaining sum set $w=z(y-z)$, with mesh $d\cdot z/(\sigma\sqrt t)$, where $d$ denotes the lattice span. After division by the right hand side of \eqref{gauss}, the sum is a Riemann sum for
\[
 \int_0^\infty w\e^{-w-w^2/(2z^2)}\,dw \ \longrightarrow\ 1 .
\]
The mesh tends to zero and the tails are uniformly bounded by sums of $w\e^{-w}$. This proves \eqref{gauss}. Since $\sqrt t\,\e^{-z^2/2}/z^2\to\e^{-s/2}$, equation \eqref{short} proves (iii) and completes Theorem~\ref{ordinary}.\hfill$\square$

\smallskip
\noindent{\footnotesize\color{slate}AI-generated preprint by OpenAI Codex. Lean checks Theorem~\ref{reg}, the finite collision criterion including \eqref{shift}, and \eqref{twineq} given twins. The constructions, the upper bound in Theorem~\ref{delay} and all subsequent results have written proofs only. No person has checked the mathematics.}
\end{document}